\documentclass[aps,prl,10pt,twocolumn,superscriptaddress,longbibliography]{revtex4-2}
\usepackage{graphicx}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,xcolor}
\definecolor{apsblue}{RGB}{24,58,108}
\usepackage[colorlinks=true,linkcolor=apsblue,citecolor=apsblue,urlcolor=apsblue]{hyperref}
\hypersetup{pdftitle={Negative Averaged Null Energy on Self-Consistent Null Lines},pdfauthor={Jiaxu Wen}}
\newtheorem{theorem}{Theorem}
\newcommand{\Gb}{\bar G}
\newcommand{\obs}{\mathcal U}
\newcommand{\RicInt}{\mathcal A}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm d}
\newcommand{\du}{\dd u}
\newcommand{\dv}{\dd v}
\newcommand{\dr}{\dd r}
\newcommand{\dx}{\dd x}
\newcommand{\dy}{\dd y}
\newcommand{\tf}{t_{\mathrm{req}}}
\newcommand{\riem}{\mathrm{Riem}}
\newcommand{\eps}{\epsilon}
\begin{document}
\makeatletter
\let\frontmatter@footnote@produce\frontmatter@footnote@produce@footnote
\makeatother
\title{Negative Averaged Null Energy on Self-Consistent Null Lines}
\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}
\date{Version 1.2.0, 31 December 2026}
\begin{abstract}
Can a quantum field have negative integrated energy along a complete achronal null geodesic in the spacetime it sources? We construct two families of exact solutions of the four-dimensional large-$N$ semiclassical Einstein equation at fixed couplings. For a single Maxwell field per copy, we average four periodic vacuum covariances and add a smooth wave. Backreaction makes a finite null segment complete while the proper time available for crossing the central region stays bounded. In the second family all geodesics are complete. A pulse of transverse zero modes on a two-torus of fixed area at infinity has positive integrated null energy in the flat metric and negative integrated null energy in its own metric. In both families the integral of the null Ricci curvature equals minus one half the integral of the squared expansion. The Ricci integral approaches zero from below as curvature and its derivatives tend uniformly to zero in the specified geodesic observer frames.
\end{abstract}
\maketitle
\setcounter{secnumdepth}{2}

\section{A self-consistent null line}

A null line is a complete null geodesic on which no two points can be joined by a timelike curve. Negative energy defocuses light, and its integral on such lines enters arguments excluding causal shortcuts~\cite{GO}. A negative integral inferred from a proposed geometry~\cite{VKD} raises a question: can a quantum state supply the stress that produces that geometry?

In Minkowski space the averaged null energy condition (ANEC) is closely tied to the positivity of null translations~\cite{Faulkner}. On a prescribed curved background a conformal rescaling can change the weights of positive and negative flux~\cite{UO,UO2}. Holographic examples also violate achronal ANEC on curved boundaries~\cite{IMM}. When the field itself sources the four-dimensional metric, the weights, the affine range and even achronality depend on the source. Graham and Olum~\cite{GO} conjectured that a self-consistent solution cannot violate ANEC on a null line. Their Condition~1 presupposes the physical applicability of semiclassical gravity; see also Sec.~4.3 of Ref.~\cite{KS}.

Flanagan and Wald~\cite{FW} found unsmeared violations for mixed states in perturbation theory around Minkowski space; achronality of the perturbed geodesic was left open~\cite{GO}. Their positivity result uses transverse smearing and long-wavelength incoming data (Sec.~VI of Ref.~\cite{FW}). In a different setting, Hochberg, Popov and Sushkov~\cite{HPS} solved static wormhole equations numerically with an approximate scalar stress. Here we construct the full stress from free-field two-point functions. The nonlinear large-$N$ mean equation admits negative integrals at positive local coupling and uniformly small curvature.

\paragraph{Equation and scales.}
We use $c=\hbar=1$ and signature \mbox{$(-+++)$}. Positive $R_{kk}=R_{ab}k^ak^b$ focuses null rays. Take $N$ independent copies in a product state $\omega^{\otimes N}$, with $G_N=\Gb/N$. Write $T^g_{ab}$ for the expectation of the renormalized stress of \emph{one full copy}. At fixed $\Gb>0$ and zero cosmological constant the large-$N$ mean equation~\cite{FW,HRV} is
\begin{equation}
 G_{ab}[g]=8\pi\Gb T^g_{ab}.\label{eq:ein}
\end{equation}
The local Einstein coefficient stays equal to one (Appendix~\ref{app:weyl}). For an affine tangent $k=\dd/\dr$ the sign in question is that of
\begin{equation}
 \RicInt_\gamma=\int_{-\infty}^{\infty} R_{kk}\,\dr
   =8\pi\Gb\int_{-\infty}^{\infty} T^g_{kk}\,\dr .\label{eq:A}
\end{equation}
The norm $|\cdot|_{\obs}$ uses the positive metric $g+2\obs^\flat\otimes\obs^\flat$ for a unit timelike observer $\obs$.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{assets/Figure_1.pdf}
\caption{\textbf{Two ways to obtain a negative integral on a complete line.} (a) Projection of the Maxwell domain and its nearest images for $j=1$. Each of the four auxiliary periods shifts the null coordinates by $(-s/2,s/2)$. A point in any nonzero image is spacelike to every point of the central rectangle. (b) Along the indicated ray the flat affine parameter ends at $\pm L$ (open circles), while the physical affine parameter $r$ diverges at the same coordinate limits. (c) For the complete pulse at $j=1$, $C_\eta$ and $C_g$ are the cumulative flat and physical null energies up to the same cut $u$, multiplied by $4\pi\Gb L$. The final values (circles) have opposite signs. The profile is $H(X)=\tfrac34\exp[-1/(1-Z^2)]$ for $|Z|<1$, zero otherwise, with $Z=6X/5$. The curves evaluate the formulas in Supplement Sec.~8.}
\label{fig:result}
\end{figure*}

\begin{theorem}\label{thm:main}
For every fixed $\Gb>0$ there are two sequences of smooth, globally hyperbolic solutions of Eq.~\eqref{eq:ein} with Hadamard states. For each integer $j\ge1$ both have a null line $\gamma_j$ with absolutely convergent $\RicInt_{\gamma_j}<0$. A smooth geodesic observer field fixes $-g(k,\obs)=1/\sqrt2$ on the line. With $L_j=j\sqrt{\Gb}$, for every integer $m\ge0$ there is a constant $C_m$ independent of $j$ such that on the entire spacetime
\begin{equation}
 L_j^{2+m}|\nabla^m\riem|_{\obs}
 +L_j^{1+m}|\nabla^{m+1}\obs|_{\obs}\le C_m .\label{eq:bounds}
\end{equation}
The first uses one Maxwell field per copy on a contractible open spacetime with finite affine range in the other null direction. The second uses two Maxwell fields and a periodic massless Dirac field on $\R^{1,1}\times T^2$. All its geodesics are complete and the transverse area on both flat ends is $3\Gb$.
\end{theorem}

We take the large-$N$ limit at each fixed $j$ before increasing $j$. For a smooth compactly supported spacetime smearing, the variance of the copy average is the one-copy variance divided by $N$. This suppression is nonuniform in the first sequence (Supplement Sec.~2). Equation~\eqref{eq:bounds} requires the existence of one observer field per solution. It puts no lower bound on the duration of an experiment, on transverse periods or on correlation lengths in the state.

\section{The stress required by focusing}\label{sec:target}

Choose a positive conformal factor depending on one null coordinate:
\begin{equation}
 g=f(u)^{-2}\eta,\qquad \eta=-2\,\du\,\dv+\dx^2+\dy^2 .\label{eq:metric}
\end{equation}
Write $\du^2$ for $\du\otimes\du$ and primes for $u$ derivatives. The Ricci tensor is $2(f''/f)\,\du^2$. Both the scalar curvature and the square of the Ricci endomorphism vanish. These identities and conformal flatness make the full local anomalous stress vanish~\cite{BC,HH}, as shown in Appendix~\ref{app:weyl}. A transported state therefore has $T^g_{ab}=f^2 T^\eta_{ab}$ with both indices down. All ten equations in Eq.~\eqref{eq:ein} reduce to the following requirement on the \emph{flat} state:
\begin{equation}
 T^\eta=\tf(u)\,\du^2,\qquad
 \tf=\frac{f''}{4\pi\Gb f^3}.\label{eq:target}
\end{equation}
In particular the transverse pressures must vanish.

Consider $\gamma$ at $v=x=y=0$. A future timelike curve strictly increases $v$, even if it winds around a transverse period. This proves global achronality. The affine parameter and its tangent are
\begin{equation}
 r(u)=\int_0^u f(z)^{-2}\,\dd z,\qquad k=f^2\partial_u .\label{eq:aff}
\end{equation}
For both profiles below, $r$ ranges over $\R$ and $ff'$ vanishes at either end. Consequently
\begin{align}
 \RicInt_\gamma&=8\pi\Gb\int f^4\tf\,\du=2\int f f''\,\du\nonumber\\
 &=-2\int (f')^2\,\du=-\tfrac12\int\theta^2\,\dr .\label{eq:sign}
\end{align}
Indeed the congruence has area density $f^{-2}$, expansion $\theta=-2ff'$ and zero shear and twist. Equation~\eqref{eq:sign} is the integrated null focusing equation~\cite{Sachs}. Zhang and Zhou~\cite{ZZ} relate the integral to squared expansion and shear in Bianchi~I cosmologies. Their static two-torus [Eq.~(44) of Ref.~\cite{ZZ}] gives zero on the nonwinding line. Here the transverse area varies along a nonwinding ray. The task is to realize Eq.~\eqref{eq:target} by a positive state on the whole domain required for completeness.

\section{Completing a finite segment with one Maxwell field}\label{sec:first}

\paragraph{Selecting one negative component.}
Use inertial null coordinates $U=(t-z)/\sqrt2$, $V=(t+z)/\sqrt2$ on the open rectangle $|U|<w$, $|V|<h$, with the whole transverse plane. Separately impose an auxiliary spatial period $sn$ for each of the four unit vectors
\begin{equation}
 n\in\left\{\frac{e_z\pm e_x}{\sqrt2},\frac{e_z\pm e_y}{\sqrt2}\right\} .
\end{equation}
Each period shifts $(U,V)$ by $(-s/2,s/2)$. If $4\max(w,h)<s$, the two null separations have opposite signs for any pair with a nonzero image shift [Fig.~\ref{fig:result}(a)]. Thus all four periodic vacuum two-point functions $W_{s,n}$ of the field strength restrict to positive kernels with the same commutator and the same local singularity. The periods are used only to construct the state. There is no identification of physical points.

For the Maxwell action density $-F_{ab}F^{ab}/4$, point splitting gives the stress for one period,
\begin{equation}
 T^{(n)}_{ab}=C_s(\eta_{ab}-4n_an_b),\qquad C_s=\frac{\pi^2}{45s^4} .\label{eq:cas}
\end{equation}
The mean of $n_i n_l$ is diagonal with entries $1/4,1/4,1/2$ along $x,y,z$. This leaves $-C_s(\dd U^2+\dd V^2)$. The source-free field $P=\sqrt{C_s}\,\dd V\wedge\dx$ contributes just $+C_s\,\dd V^2$. Hence the centered quasifree state with covariance
\begin{equation}
 W=\tfrac14\sum_n W_{s,n}+P\otimes P\label{eq:W}
\end{equation}
has $T^\eta=-C_s\,\dd U^2$. The last term is a smooth positive symmetric bisolution; it supplies the variance of a random classical shift of this same field. Supplement Secs.~1 and 2 derive positivity and Eq.~\eqref{eq:cas} from the image sum.

\paragraph{Choosing the affine ends.}
Set $U=\delta u$, $V=v/\delta$. Equation~\eqref{eq:target} now requires $f''=-4\pi\Gb C_s\delta^2 f^3$. Define
\begin{equation}
 J=\int_0^1\frac{\dd q}{\sqrt{1-q^4}},
 \qquad p''=-2J^2p^3,
 \label{eq:p}
\end{equation}
with $p(0)=1$, $p'(0)=0$ and derivatives taken in $X=u/L$. The first integral $(p')^2=J^2(1-p^4)$ places its first zeros at $X=\pm1$, with slopes $\mp J$. For $L=L_j$ choose
\begin{align}
 s&=\frac{1+1/j}{16}\sqrt{\Gb},\qquad h=s/8,\nonumber\\
 w&=\frac{J}{\sqrt{2\pi\Gb C_s}},\qquad \delta=w/L .\label{eq:width}
\end{align}
Since $J<2$ and $s\le\sqrt{\Gb}/8$, $4w/s=4Js/\sqrt{2\pi^3\Gb/45}<1$. Thus $f=p(u/L)$ solves the equation throughout $|u|<L$, $|v|<\delta h$, exactly where the state is defined. Flat causal diamonds with endpoints in this set stay inside it by monotonicity of both null coordinates. They are compact, and strong causality survives the conformal rescaling.

Near either end $f\sim J(1-|u|/L)$, so Eq.~\eqref{eq:aff} sends the endpoints to infinite affine distance [Fig.~\ref{fig:result}(b)]. Here $R_{kk}=-4J^2 f^6/L^2$ decays as $|r|^{-6}$ at fixed $L$. Multiplying Eq.~\eqref{eq:p} by $p$ and using the first integral gives $\int_{-1}^1 p^4\,\dd X=2/3$. We obtain
\begin{equation}
 \RicInt_\gamma=-\frac{8J^2}{3L}.\label{eq:first}
\end{equation}
The two affine halves contribute equally. The $\partial_v$ rays, in contrast, have affine length $2wh/L$ in the normalization of Appendix~\ref{app:frame}. In coordinates $u/j,jv$ the metrics agree on overlaps. The observers are increasingly boosted; their proper time from the center to the future edge is $\sqrt2 wh/L$.

There is also a frame-independent constraint. Any timelike segment in $|U|\le w/2$ has duration at most $2\sqrt{wh}/p(1/2)$ by Cauchy--Schwarz. For a constant negative Maxwell source with this affine completion, the timelike quantum energy inequality~\cite{FP} gives $wh\le63\Gb/(16\pi J^2)$ (Appendix~\ref{app:duration}). Thus the central region stays short even for observers other than $\obs$.

\section{A pulse in a geodesically complete spacetime}\label{sec:second}

Can one remove the finite interval in $v$? Take both null coordinates on $\R$ and put $x,y$ on a square torus of coordinate area $A=3\Gb$. Two independent Maxwell fields in the reduced field-strength theory~\cite{FL} and one four-component massless Dirac field have vanishing total flat vacuum stress with periodic spin structure. At each spatial momentum the Maxwell fields contribute four polarizations; the Dirac vacuum contributes the negative of the same tensor~\cite{Sah}. This cancellation removes all static pressures. It leaves a discrete zero-transverse-momentum sector with finite weight $1/A$.

\paragraph{An inverse construction.}
Each Maxwell field has two independent currents $J_i(u)=\sqrt A F^{(0)}_{ui}$, $i=x,y$, in its transverse zero mode. Change only these $c_0=4$ chiral currents. For a smooth increasing diffeomorphism $Y$ with $Y'>0$, replace the vacuum covariance by its pullback:
\begin{align}
 K_0(u,w)&=-\frac{1}{4\pi(u-w-i0)^2},\nonumber\\
 K_Y(u,w)&=Y'(u)Y'(w)K_0(Y(u),Y(w)).\label{eq:pull}
\end{align}
The pullback is positive, and $K_Y-K_0$ is smooth and symmetric. The other mode blocks remain in their vacua. At coincidence the difference is $-\{Y,u\}/(24\pi)$, with $\{Y,u\}=Y'''/Y'-3(Y''/Y')^2/2$. Thus with $q=(Y')^{-1/2}$ the sole stress component is~\cite{FH}
\begin{equation}
 t_Y=\frac{c_0}{12\pi A}\frac{q''}{q}.\label{eq:schw}
\end{equation}
This Schwarzian derivative comes from a change of state at fixed flat metric. Supplement Secs.~3 and 4 construct the four-dimensional states, including the flux constraints.

To match the coefficient of $f''$ in Eq.~\eqref{eq:target}, set
\begin{equation}
 \alpha=\frac{3A}{c_0\Gb}=\frac94,\qquad
 q=\exp\!\left[\frac{\alpha}{2}(1-f^{-2})\right].\label{eq:q}
\end{equation}
Then $q'/q=\alpha f'/f^3$. Differentiating once leaves a residual with a definite sign for $3f^2>\alpha$:
\begin{equation}
 \tf-t_Y=\frac{1}{4\pi\Gb}\frac{3f^2-\alpha}{f^6}(f')^2 .\label{eq:square}
\end{equation}
Add $P\otimes P$ to the first Maxwell covariance with
\begin{equation}
 P=\frac{\sqrt{3f^2-\alpha}}{\sqrt{4\pi\Gb}}\frac{f'}{f^3}\,\du\wedge\dx .\label{eq:P}
\end{equation}
This smooth Maxwell wave uses the signed derivative $f'$, so it is regular at every extremum. Equations~\eqref{eq:schw}--\eqref{eq:P} realize the exact nonlinear source.

Choose a nonzero real $H\in C_c^\infty(-1,1)$ with $|H'|\le1$. Set $\eps=1/(4j)$ and
\begin{align}
 Y(u)&=u+\eps L H(u/L),\nonumber\\
 f(u)&=[1+\alpha^{-1}\log Y'(u)]^{-1/2}.\label{eq:pulse}
\end{align}
Starting with $Y$ enforces $\int(Y'-1)\,\du=0$, the condition for matching the identity on both tails (Supplement Sec.~5). Since $3/4\le Y'\le5/4$, we have $3/4<f^{-2}<4/3$, with a uniform margin, as required. The physical period $\sqrt A/f$ stays of order $\sqrt{\Gb}$. On both flat ends, $|u|\ge L$, the observers have a common inertial normalization. The spacetime is globally hyperbolic and all geodesics are complete (Appendix~\ref{app:frame}).

\paragraph{Opposite signs for the same pulse.}
The complete flat integral is positive by parts, whereas the physical integral has the extra weight $f^4$:
\begin{align}
 4\pi\Gb\int\tf\,\du &=3\int f^{-4}(f')^2\,\du>0,\nonumber\\
 4\pi\Gb\int T^g_{kk}\,\dr &=-\int(f')^2\,\du<0 .\label{eq:signs}
\end{align}
Both integrands have compact support [Fig.~\ref{fig:result}(c)]. The magnitude of $\RicInt_\gamma$ is of order $\eps^2/L=1/(16j^3\sqrt{\Gb})$; the term linear in the amplitude integrates to zero. The same state determines the flux and its gravitational weight. One can use this matter content in the first family as well by putting the extra fields in transported Minkowski vacua.

\section{What controls the sign?}

For the pulse the boundaries of the chronological future and past of $\gamma$ coincide at $v=0$. Given $v>0$, one can start sufficiently far back on $\gamma$ that $2\Delta u\Delta v$ exceeds the squared transverse distance. The past follows by reversal. Both boundaries therefore have the same expansion, which varies across the pulse. Wall's generalized second law argument~\cite{Wall} compares the two expansions and uses linearized focusing [Eq.~(27)]. Their difference vanishes here, whereas the common expansion square gives all of Eq.~\eqref{eq:sign}. Entropy monotonicity on either side and gravitational energy-entropy bounds~\cite{FR} would supply additional hypotheses.

There is also a distinction between the generator of translations and the physical flux. Applying a positivity result for a specified translation or modular inclusion~\cite{Faulkner,QNEC} requires identifying its generator. For the four excited currents the integral of the quadratic density normal ordered in $r$ is positive. The density is
\begin{equation}
 \mathcal E_r=\frac{A}{f^2}T^g_{kk}-\frac{c_0}{24\pi}\{u,r\},\qquad
 \{u,r\}=R_{kk}.\label{eq:reference}
\end{equation}
The first term is the flux integrated over each cut of area $A/f^2$; even this term alone has positive integral in $r$. Normalizing by the area at each cut recovers the negative line integral. The second term changes the vacuum subtraction. Although $Y-u$ vanishes on both tails, $r-u$ approaches different constants (Supplement Sec.~7).

The two short scales delimit the result. In the first solution the flat segment is incomplete, unlike the complete ray in the flat-tube scalar argument~\cite{FOP}. In both families the null convergence hypothesis of the curved-background scalar theorem~\cite{KO} fails. In the second solution the transverse area sets the strength of the zero modes: for a source built from these currents obeying the chiral energy inequality~\cite{FH} and additional nonnegative flux, $A\ge c_0\Gb\sup f^2$ excludes nonconstant compact pulses (Supplement Sec.~5). 

\paragraph{Physical scales.}
At fixed $j$, the Planck length $\sqrt{G_N}=\sqrt{\Gb/N}$ tends to zero. The usual species estimate for a fixed number of light fields per copy gives a length of order $\sqrt{N G_N}=\sqrt{\Gb}$~\cite{species}. The bounds on $wh$ and $A$ keep the central duration in the first family and the transverse period in the second of order $\sqrt{\Gb}$ or smaller. The pulse becomes arbitrarily long along the ray, yet the relative weight $1/A$ of the transverse zero modes stays fixed. The large-$N$ limit suppresses fluctuations at fixed smearing while preserving this weight.

A perturbation of the torus area can probe fields left in their vacua in the construction. Its gravitational response requires varying the full renormalized stress, including the nonlocal part~\cite{AMM,HRV}. This calculation is distinct from fixing the local coupling in Eq.~\eqref{eq:ein} or changing the reference for four currents in Eq.~\eqref{eq:reference}.

Both sequences have strictly negative integrals at every finite $j$, tending to zero from below. The sign is thus compatible with arbitrarily small curvature in the stated frames. Whether it persists with macroscopic separation of all relevant scales and controlled gravitational response remains open.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25820426/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820426}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations.
\end{acknowledgments}
\clearpage
\section*{End Matter}
\appendix
\setcounter{secnumdepth}{1}
\section{The four-dimensional stress tensor}\label{app:weyl}

We use conserved locally covariant Hadamard subtraction for the Maxwell field~\cite{BF} and the massless Dirac field~\cite{DHP}. We normalize the Minkowski vacuum stress to zero, absorb the constant and Einstein terms in the fixed $\Lambda=0$ and $\Gb$, and set the independent gravitational curvature-squared couplings to zero at one fixed scale. Neither the Maxwell nor the massless Dirac action couples a matter operator to $R$ in the manner of a nonminimal scalar. Thus the local coefficient of $G_{ab}$ in Eq.~\eqref{eq:ein} is one everywhere, with no state-dependent denominator.

The Hodge star on two-forms is unchanged, preserving the source-free Maxwell equations and symplectic pairing. The field-strength kernel is unchanged in the same coordinates. The extra inverse metric in its covariant stress multiplies smooth state differences by $f^2$. For spinors the map $\psi_g=f^{3/2}\psi_\eta$ preserves the Dirac inner product and gives the same weight for the symmetric stress. On the null cotangent shell the rescaled Hamilton vector field is $f^2$ times the flat one, preserving the Hadamard frequency condition. All these statements are local near the diagonal; in particular the smooth winding terms on the torus have the same stress weight.

It remains to transport the local Minkowski reference. On a conformally flat metric the Euler contribution to its stress is proportional to~\cite{BC,HH}
\begin{align}
 &g_{ab}\!\left(\tfrac12 R^2-R_{cd}R^{cd}\right)
 +2R_{ac}R^c{}_b-\tfrac43 RR_{ab}.\label{eq:euler}
\end{align}
Each term vanishes. So does the variation of the Weyl-squared action. The $\Box R$ ambiguity adds a multiple of the $R^2$ variation, built from $\nabla_a\nabla_bR$, $g_{ab}\Box R$, $RR_{ab}$ and $g_{ab}R^2$, all zero. This establishes vanishing of the full anomalous tensor separately for each species. The source is conserved: $f^{-2}\du=-g(\partial_v,\cdot)$ is parallel, and the coefficient depends only on $u$. Supplement Sec.~6 gives the transport and subtraction details.

\section{Geodesics and uniform frame estimates}\label{app:frame}

In the affine coordinate of Eq.~\eqref{eq:aff} the metric reads
\begin{equation}
 g=-2\,\dr\,\dv+a(r)^2(\dx^2+\dy^2),\qquad a=1/f .
\end{equation}
For the pulse $a$ is bounded above and away from zero on $\R$. A geodesic lifts in the transverse directions to one on the plane. With dots denoting affine derivatives, $\dot r$ and $a^2\dot{\mathbf x}_\perp$ are constant. If $\dot r\ne0$, the conserved norm determines a bounded $\dot v$. For $\dot r=0$, $\ddot v=-a(\dd a/\dr)|\dot{\mathbf x}_\perp|^2$ is constant. This proves timelike, null and spacelike completeness. Constant $(u+v)/\sqrt2$ slices are Cauchy since they are so in the flat product.

In both families take $E_+=k$, $E_-=\partial_v$, $E_i=f\partial_i$ for $i=x,y$ and $\obs=(E_++E_-)/\sqrt2$. This frame is orthonormal in the positive metric of $\obs$. The only nonzero connection entries are
\begin{equation}
 \nabla_{E_i}E_+=-ff'E_i,\qquad
 \nabla_{E_i}E_l=-ff'\delta_{il} E_- .
\end{equation}
Thus $\obs$ is geodesic. Up to symmetries $R_{+i+l}=f^3f''\delta_{il}$. All connection and curvature components are $L^{-1}$ and $L^{-2}$, respectively, times smooth bounded functions of $X=u/L$, uniformly with all $X$ derivatives. For the first family $p$ extends smoothly to $[-1,1]$; for the second use Eq.~\eqref{eq:pulse} on $0\le\eps\le1/4$. Only $E_+=L^{-1}f^2\partial_X$ differentiates these functions nontrivially. Each covariant derivative therefore costs one more factor $L^{-1}$, including every frame connection term. This proves Eq.~\eqref{eq:bounds}.

\section{Duration of a timelike passage}\label{app:duration}

Consider the first family. A future timelike segment in $|U|\le w/2$ has $f=p(U/w)\ge p(1/2)$. Dropping the transverse displacement in its proper time element and using Cauchy--Schwarz gives
\begin{equation}
 \tau_g\le\frac{\int \sqrt{2\dot U\dot V}\,\dd\lambda}{p(1/2)}
 \le\frac{\sqrt{2\Delta U\Delta V}}{p(1/2)}\le\frac{2\sqrt{wh}}{p(1/2)} .
\end{equation}
Dots denote derivatives in any increasing parameter $\lambda$.

One can bound $wh$ without choosing the image state. Suppose a Maxwell Hadamard state on the flat rectangle has $T^\eta=-B\,\dd U^2$, $B>0$, with the central data and affine completion of Sec.~\ref{sec:first}. Then $Bw^2=J^2/(2\pi\Gb)$. On the inertial segment at $x=y=0$,
\begin{equation}
 U=w\tau/T,\quad V=h\tau/T,\quad T=\sqrt{2wh},
\end{equation}
the energy density is $-Bw^2/T^2$, where $\tau$ is flat proper time. Sample with the square of $b_T(\tau)=T^{-1/2}b(\tau/T)$, for real $b\in C_c^\infty(-1,1)$ with $\|b\|_2=1$.

The bound in the Maxwell difference inequality~\cite{FP} uses only the reference two-point function on the sampling support. On the contractible causally convex rectangle we can take the restricted Minkowski vacuum. For two polarizations the inertial bound is $\|b_T''\|_2^2/(8\pi^2)$ (Ref.~\cite{FP}, \href{https://arxiv.org/abs/gr-qc/0303106}{Theorem V.1 and Eqs.~(98)--(102)}). In the massless case the inner integral in Eq.~(102) gives the fourth power of the frequency divided by four, and Parseval gives the derivative norm. Thus
\begin{equation}
 \frac{Bw^2}{T^2}\le\frac{\|b''\|_2^2}{8\pi^2 T^4},\qquad
 wh\le\frac{\|b''\|_2^2}{8\pi J^2}\Gb .
\end{equation}
The polynomial $b_0(z)=(1-z^2)^2$ on $[-1,1]$ vanishes with its first derivative at the ends and hence admits compact smooth approximation in $H^2_0(-1,1)$. Its squared norm is $256/315$ and that of $b_0''$ is $128/5$. Normalizing and taking the limit gives $wh\le63\Gb/(16\pi J^2)$ for this constant flat source and affine completion.

\clearpage
\interlinepenalty=10000
\bibliography{assets/References}
\end{document}